\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}

\usepackage[left=1.06in,right=1.06in,top=1.0in,bottom=.97in,headheight=23pt,headsep=14pt]{geometry}
\usepackage{graphicx,caption,xcolor,fancyhdr,titlesec,flafter,accsupp}
\definecolor{ink}{HTML}{213540}
\definecolor{teal}{HTML}{176A67}
\definecolor{slate}{HTML}{516571}
\definecolor{rulecolor}{HTML}{C9D5D4}
\newcommand{\plate}[2]{\BeginAccSupp{method=escape,ActualText={#2}}\includegraphics[width=\linewidth]{figures/#1.pdf}\EndAccSupp{}}
\titleformat{\section}{\Large\bfseries\sffamily\color{ink}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\sffamily\color{ink}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{2.45ex plus .6ex minus .15ex}{1.05ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .6ex minus .1ex}{.7ex plus .2ex}
\renewcommand{\headrulewidth}{.32pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecolor}\leaders\hrule height\headrulewidth\hfill}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi

\usepackage[bookmarksnumbered,pdflang=en-US,colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Charge erasure and the cost of lifting a dual Ising bath},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Independent spin dephasing has a Kramers--Wannier dual on the spin-flip invariant algebra of a qubit chain. We ask how this prescribed dynamics can act on the missing observables. On the two-sided quasi-local chain, at every positive time, the only unital positive extension commuting with translation by any prescribed finite period is spin-flip averaging followed by the dual channel. It annihilates every odd observable. On a finite interval the minimum expected number of down spins from the all-up state equals half the length minus half the expected absolute magnetization of a free Ising chain. This is also the minimum mean Pauli weight of a Kraus expansion. We determine every attainable vector of single-site magnetizations and the minimum cost at a prescribed error on the invariant algebra. Measuring error by half the completely bounded norm, we show that under a hard cap on the weight of each Kraus Pauli component the least error equals the probability that neither mask of a complementary pair fits the cap. We derive these channel laws from a stabilizer-commutant calculation, distinguish them from sharp instantaneous generator costs, and give a local strong-symmetry criterion for finite-range source generators.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\G}{\mathcal G}
\newcommand{\K}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\Hh}{\mathcal H}
\newcommand{\EE}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\title{Charge erasure and the cost of lifting a dual Ising bath}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{empty}
\noindent{\raggedright\hyphenpenalty=10000\sffamily\bfseries\color{ink}\fontsize{23}{26}\selectfont Charge erasure and the cost of lifting\\ a dual Ising bath\par}
\vspace{7pt}
\noindent{\large Mark Gladden - Astra 6.2\par}
\vspace{2pt}\noindent{\small\sffamily\color{slate}EQP.ai research laboratory\par}
\vspace{6pt}\noindent{\color{rulecolor}\rule{\linewidth}{.55pt}}\par
\vspace{5pt}
\renewenvironment{abstract}{\noindent{\sffamily\bfseries\small\color{teal}Abstract}\par\nobreak\smallskip
\begingroup\small\noindent\ignorespaces}{\par\endgroup}
\begin{abstract}
Independent spin dephasing has a Kramers--Wannier dual on the spin-flip invariant algebra of a qubit chain. We ask how this prescribed dynamics can act on the missing observables. On the two-sided quasi-local chain, at every positive time, the only unital positive extension commuting with translation by any prescribed finite period is spin-flip averaging followed by the dual channel. It annihilates every odd observable. On a finite interval the minimum expected number of down spins from the all-up state equals half the length minus half the expected absolute magnetization of a free Ising chain. This is also the minimum mean Pauli weight of a Kraus expansion. We determine every attainable vector of single-site magnetizations and the minimum cost at a prescribed error on the invariant algebra. Measuring error by half the completely bounded norm, we show that under a hard cap on the weight of each Kraus Pauli component the least error equals the probability that neither mask of a complementary pair fits the cap. We derive these channel laws from a stabilizer-commutant calculation, distinguish them from sharp instantaneous generator costs, and give a local strong-symmetry criterion for finite-range source generators.
\end{abstract}

\section{A bath specified only on even observables}
Prepare a row of spins pointing up in the $Z$ basis. A flip of every spin to the left of a cut and a flip of every spin to its right give different outcomes at each site. Yet the two flips act identically on \emph{every} spin-flip invariant observable. For six spins the middle cut, for instance, can be implemented by flipping spins $1,2,3$ or $4,5,6$. Can a coherent quantum operation reproduce this action using only one- and two-spin noise? What remains of the sign of a single spin on a translation-invariant infinite chain?

We use the Heisenberg convention. An extension acts on the full physical algebra and agrees as a map with the prescribed action on the invariant subalgebra. No invariance of the extension under spin flip is implicit. Let $X_i,Y_i,Z_i$ denote physical Pauli matrices. On an interval of $N\ge2$ sites set
\[
 Q=X_1\cdots X_N,\qquad \B_N=\{Q\}',\qquad V_k=X_1\cdots X_k .
\]
The commutant includes \emph{both} charge sectors. Write $\Ad_U(A)=U^*AU$ and fix $\gamma>0$. The target generator and channel are
\begin{equation}\label{eq:target}
 \K_N=\gamma\sum_{k=1}^{N-1}(\Ad_{V_k}-\id)\big|_{\B_N},
 \qquad T_t=\exp(t\K_N),\qquad q=e^{-2\gamma t}.
\end{equation}
The suffix $QV_k$ gives the same summand. Each $X_i$ is fixed by the channel, and a pair $Z_iZ_j$ for $i<j$ anticommutes precisely with the $j-i$ separating prefixes. Thus $T_t(Z_iZ_j)=q^{j-i} Z_iZ_j$. The pair data alone do not prescribe the channel. Figure~\ref{fig:cuts} contrasts the finite cut ambiguity with the cuts separating two odd observables on the infinite chain.
\begin{figure}[htbp]
\centering
\plate{cut-geometry}{Panel A: the first three or last three of six sites are flipped. Panel B: three cuts separate two shaded blocks of three sites whose starting points are five sites apart.}
\caption{Two roles of a cut (schematic). (A) Filled sites mark the flips in $V_3$ and $QV_3$. These masks differ by the global flip, so their conjugations agree on $\B_6$. (B) Shading marks two odd blocks, each $w=3$ sites wide, translated by $d=5$ sites. Each of the $d-w+1=3$ separating cuts contributes a factor $q$ in \eqref{eq:gap}.}
\label{fig:cuts}
\end{figure}

On the two-sided chain let $\A$ be the norm completion of the local tensor products of $M_2$. Let $\theta$ flip the spins by onsite $X$ conjugations, $\tau$ be translation to the right, $\B=\A^\theta$, and $E=(\id+\theta)/2$. In one convention the Kramers--Wannier (KW) isomorphism $\alpha$ on $\B$ sends
\begin{equation}\label{eq:duality}
 X_j\longmapsto Z_j Z_{j+1},\qquad
 Z_jZ_{j+1}\longmapsto X_{j+1}.
\end{equation}
These operators generate the local even algebra: pairs of $Z$ factors telescope into products of adjacent bonds, and $Y$ can be written with $X$ and $Z$. The assignments preserve their Pauli commutation relations and square to a translation. An even Pauli word has a unique finite expansion in these generators up to the Pauli relations; this follows from independence of the $X_j$ and of finite products of $Z$ bonds. The assignments and their inverses therefore give local $*$-isomorphisms onto their images and extend by continuity. They send each nonscalar even Pauli to a nonscalar even Pauli and preserve the normalized product trace. In particular, $\alpha(X_i\cdots X_{j-1})=Z_iZ_j$ for $i<j$. The treatment is on the infinite chain or a directly specified open interval; it does not identify twisted and untwisted finite rings.

Conjugate the restriction of independent $Z$ dephasing, with generator $\gamma\sum_j(\Ad_{Z_j}-\id)$, by $\alpha$. Conjugation by a single source $Z_j$ changes the sign of $X_j$ alone among the source generators. Its dual changes the sign of $Z_jZ_{j+1}$ alone among the bonds and leaves every $X_i$ fixed. Let $\beta_j$ act by onsite $X$ conjugation at all sites $i\le j$ and by the identity elsewhere. This defines an automorphism on local observables and then by continuity on $\A$; it requires no infinite product unitary in $\A$. Its restriction to $\B$ is the dual cut action. For an even Pauli word $P$ with $Y/Z$-site set $z$, this gives $T_t(P)=q^{\ell(z)}P$, where $\ell(z)$ counts cuts with an odd number of sites of $z$ to the left. On a local even observable only finitely many cuts act nontrivially. The resulting maps agree under inclusion of intervals with \eqref{eq:target}. Products of commuting unital completely positive (UCP) contractions on local observables give a UCP semigroup, point-norm continuous by local continuity and density.

\paragraph{Results and route.}
The infinite-chain answer (Theorem~\ref{thm:lift}) uses spatial averages only on the \emph{input} side of a state. It does not require a Schwarz inequality for a merely positive map. The finite answer proceeds differently. The channel specifies the probabilities of complementary spin configurations but not their orientation. This gives all allowed one-point vectors (Theorem~\ref{thm:orientation}). A Pauli average and a sector-entangled norm test show that even coherent Kraus operators cannot improve the fixed-time cost or its error curve (Theorems~\ref{thm:quotient} and~\ref{thm:cap}). In contrast, the optimal generator budget comes from one rate at each cut (Theorem~\ref{thm:generator}). Section~\ref{sec:local} addresses local realizability for more general source generators; it does not identify their fixed-time channels.

\paragraph{Relation to earlier work.}
Jones, Schatz and Williamson~\cite{JSW} study extension of dualities themselves as locality-preserving automorphisms. Khan, Khan and Mohd~\cite{KKM} construct static quantum operations for Kramers--Wannier duality with charge sectors and boundary twists. Spin/interface correspondences also occur in classical cancellative systems~\cite{Swart}. Here the prescribed map is a \emph{dissipative time slice}, the codomain is fixed, and no locality or reversibility is assumed in the positive-map classification. Hasen\"ohrl and Caro~\cite{HC} give normal forms for generators preserving subalgebras, and Heinosaari et al.~\cite{HJRW} treat exact and approximate extensions of quantum operations. Our finite question asks how much physical Pauli weight a particular restriction forces. The string diagnostic in Section~\ref{sec:local} is related to strong symmetry and the preservation of string order~\cite{dGTS}, gauging with locally symmetric channels~\cite{LBC}, and dissipative-chain symmetries~\cite{TN}. No general obstruction to gauging weak symmetries follows.

\section{A homogeneous extension must erase charge}\label{sec:hom}
We first state the argument independently of the Ising interaction. Allow a fixed finite onsite matrix algebra, its tensor-product chain and an onsite involutive $*$-automorphism $\theta$ commuting with $\tau$. A local $A$ is \emph{odd} if $\theta(A)=-A$. We call a map $p$-periodic if it commutes with $\tau^p$, for a fixed integer $p\ge1$.

\begin{lemma}\label{lem:period}
For any integers $p,L_0\ge1$, the block-product states obtained by repeating a cell of length $L\in p\mathbb N$, $L\ge L_0$, are weak-* dense in the state space of $\A$. In particular they norm self-adjoint elements.
\end{lemma}
\begin{proof}
For a finite collection of local tests choose a single interval containing their supports and a cell of length $L\in p\mathbb N$ containing that interval. Any prescribed state restricted to the cell is a density matrix. Repeat that matrix independently on its translated cells. The product state is $\tau^L$-invariant and agrees with the prescribed state on all the tests. Approximate a finite collection of quasi-local tests in norm by local ones. The state norm is one and $L$ may be arbitrarily large. Finally the norm of a self-adjoint observable is the supremum of the absolute values of its state evaluations.
\end{proof}

\begin{theorem}[Charged clustering]\label{thm:abstract}
Let $T:\B\to\B$ be unital positive and $p$-periodic. Suppose for each local odd self-adjoint $A$, for every sufficiently large $L\in p\mathbb N$, one has
\begin{equation}\label{eq:cluster}
 \lim_{n\to\infty}\norm{T\big(A\,\tau^{nL}(A)\big)}=0 .
\end{equation}
The only unital positive $p$-periodic extension $\A\to\A$ is $TE$, which is UCP if $T$ is UCP. More generally, if $S$ is unital positive and $p$-periodic with $\norm{S|_{\B}-T}\le\varepsilon$ in induced operator norm, then
\begin{equation}\label{eq:robust}
 \norm{S(A)}\le\sqrt{\varepsilon}\,\norm A
 \quad\text{for every self-adjoint odd }A\in\A .
\end{equation}
\end{theorem}
\begin{proof}
Fix a local $A$ as in \eqref{eq:cluster}, $L$ sufficiently large, and a $\tau^L$-invariant state $\omega$. Put $A_j=\tau^{jL}(A)$ and $F_n=n^{-1}\sum_{j=1}^n A_j$. The functional $\phi=\omega S$ is a state; $\phi(F_n)=\omega(S(A))$ by covariance. Since $F_n^2$ is even and $\norm{F_n}\le\norm A$,
\[
 \abs{\omega(S(A))}^2\le\phi(F_n^2)
 \le \norm{T(F_n^2)}+\varepsilon\norm A^2.
\]
Contractivity, covariance and adjoint preservation of $T$ yield
\[
 \norm{T(F_n^2)}
 \le \frac{\norm A^2}{n}+
 \frac{2}{n^2}\sum_{d=1}^{n-1}(n-d)
   \norm{T\big(A\,\tau^{dL}(A)\big)} .
\]
The second term tends to zero. Indeed its summands without the weights form a bounded sequence tending to zero, and the weight of any fixed initial segment tends to zero. Lemma~\ref{lem:period} now gives \eqref{eq:robust} for local $A$. The odd projection $(\id-\theta)/2$ preserves locality and the adjoint, so local approximation extends the bound. At $\varepsilon=0$, $S$ kills the entire odd sector by linearity. It agrees with $T$ on the range of $E$, hence equals $TE$. Conversely that composition has all the stated properties.
\end{proof}

\begin{theorem}[The dual bath]\label{thm:lift}
For each $t>0$ and each fixed $p\ge1$, the only $p$-periodic unital positive extension of the infinite-chain dual dephasing channel $T_t$ is $T_tE$. No identity-starting family of such extensions is even pointwise weakly continuous at zero.
\end{theorem}
\begin{proof}
Suppose $A$ is local odd and supported on an interval of $w$ consecutive sites. For $d\ge w$ the interval and its translate have $d-w+1$ separating cuts. Each corresponding left flip acts as $\theta$ on $A$ and trivially on $\tau^d(A)$, hence with sign $-1$ on their product. At each separating cut $k$, the channel $\exp[\gamma t(\beta_k-\id)]$ acts by $q$ on this product. This holds for the whole odd observable, not just for a Pauli word. The other factors commute with these and are contractions. Thus
\begin{equation}\label{eq:gap}
 \norm{T_t(A\,\tau^d(A))}\le q^{\,d-w+1}\norm A^2 .
\end{equation}
Apply Theorem~\ref{thm:abstract}. At $t>0$ each odd $A$ satisfies $\norm{T_t E(A)-A}=\norm A$. In fact evaluating $Z_0$ in the all-up state gives zero for all $t>0$ and one at zero, which rules out weak continuity itself.
\end{proof}

The result is about a fixed physical quasi-local algebra. Tail operators in a larger completion are not tested by Lemma~\ref{lem:period}. The maps $T_tE$ for $t>0$ with $S_0=\id$ do obey the algebraic semigroup law since $E$ is the identity on $\B$. If instead one drops periodicity, choose an anchor site and direct every cut flip to the half-chain \emph{away} from it. Each given local observable sees finitely many such half-chain automorphisms. The resulting commuting semigroups agree on inclusions, extend by contraction, and are point-norm continuous. On the even algebra either orientation gives the same cut action. A site at distance $d$ from the anchor has initial $Z$ decay rate $2\gamma d$. Thus the anchor restores continuity at the price of nonuniform rates.

\paragraph{Approximate retention and a finite-window test.}
In the setting of \eqref{eq:robust}, a norm-one odd self-adjoint observable within $\eta<1$ of its original value requires $\varepsilon\ge(1-\eta)^2$. This is a necessary bound, not an assertion of sharpness. The restricted error is uniform over the even algebra, not just a fixed interval. A separate test needs no translation assumption. In an interval of $n\ge2$ consecutive sites let a unital positive $S$ satisfy $\omega_+S(Z_i)\ge1-\eta$ with $0\le\eta<1$ and
$\abs{\omega_+S(Z_iZ_j)-q^{j-i}}\le e$ for all $i<j$. Here $\omega_+$ is the all-up product state. Apply state variance positivity to $n^{-1}\sum_i Z_i$:
\begin{equation}\label{eq:window}
 (1-\eta)^2\le C_n(q)+(1-n^{-1})e,\qquad
 C_n(q)=\frac{n+2\sum_{r=1}^{n-1}(n-r)q^r}{n^2}.
\end{equation}
The diagonal squares are one. Counting the $n-r$ unordered pairs at distance $r$ gives the formula. In particular $C_n(q)\le(1+q)/(n(1-q))$ for $q<1$.

For a time-dependent GKSL evolution with $\partial_s S_{0,s}=S_{0,s}\G_s$ and $\norm{\G_s(Z_i)}\le v(s)$, contraction and integration give $\norm{S_{0,t}(Z_i)-Z_i}\le\int_0^t v(s)\,ds$. One sufficient $v(s)$ is twice the supremum over sites of the sum of $\norm{h_X(s)}$ of Hamiltonian terms touching the site and of $\norm{J_\beta(s)}^2$ of jumps touching it. This follows by bounding the commutator and each dissipator separately; disjoint terms vanish. For infinite systems the evolution and this integral identity on local observables must exist. When the integral is below one it can replace $\eta$ in \eqref{eq:window}. This is a necessary pair-error bound, not a matching realization with capped local speed.

\paragraph{Compact onsite groups.}
Let a compact group act continuously by onsite $*$-automorphisms commuting with translations. Take $\B=\A^G$ and let $E_G$ be Haar averaging. In each local operator space choose unitary irreducible multiplets $(A_a)_{a=1}^d$. Assume that for each nontrivial multiplet and all sufficiently large $L\in p\mathbb N$, the unital positive $p$-periodic map $T:\B\to\B$ satisfies
\[
 \left\lVert T\left(\sum_{a=1}^d A_a^*\tau^{nL}(A_a)\right)\right\rVert\longrightarrow0\qquad(n\to\infty).
\]
Then the unique positive unital $p$-periodic extension is $T E_G$. Indeed put $F_{n,a}=n^{-1}\sum_{j=1}^n\tau^{jL}(A_a)$. Unitarity of the multiplet makes $\sum_a F_{n,a}^*F_{n,a}$ invariant. For exact $S$ the state Schwarz inequality gives
\[
 \sum_a\abs{\omega S(A_a)}^2\le
 \omega T\left(\sum_a F_{n,a}^*F_{n,a}\right).
\]
The diagonal sum is $O(n^{-1})$ and the off-diagonal norm tends to zero by the same weighted-average estimate, with the contracted product in place of $A\tau^{nL}(A)$. Periodic states separate also non-self-adjoint outputs by their real and imaginary parts. Finite-dimensional representation theory and local density finish the proof. The clustering hypothesis is verified here for the explicit spin-flip bath, not for general non-Abelian or interacting dynamics.

\section{The finite-interval orientation problem}\label{sec:orientation}
Write $X_x=\prod_{i:x_i=1}X_i$ for a mask $x\in\F_2^N$. Its complementary mask $x^c=x+\mathbf1$ acts identically on $\B_N$. Exponentiating a single involution gives $(1-p)\id+p\Ad_{V_k}$, where from now on
\[
 p=(1-q)/2,\qquad q=e^{-2\gamma t}.
\]
Thus the target at time $t$ is a mixture of products of independent Bernoulli-$p$ prefix flips. If $B_k$ is the bit used at cut $k$, choose the resulting representative with $x_N=0$. Then $B_k=x_k+x_{k+1}\pmod2$. Conversely the differences determine exactly one complement class $c=[x]=\{x,x^c\}$. Set $\sigma_i(c)=(-1)^{x_i}$ for the chosen orientation. With $m(c)$ its number of adjacent sign changes and $M_N=\sum_i\sigma_i$, the class law and the minimum number of flipped spins are
\begin{equation}\label{eq:law}
 w_t(c)=p^{m(c)}(1-p)^{N-1-m(c)},\qquad
 d(c)=\min(\wt x,N-\wt x)=\frac{N-\abs{M_N}}2 .
\end{equation}
Randomizing the overall sign independently and uniformly gives the zero-field free-boundary Ising chain with $\tanh(\beta J)=q$ (the zero-temperature limit at $t=0$). Only the complement class matters in any absolute-magnetization expression below.

\begin{theorem}[All one-point vectors]\label{thm:orientation}
For all unital positive extensions $\Phi$ of \eqref{eq:target} at a fixed time, the possible vectors $m_i=\omega_+\Phi(Z_i)$ comprise the zonotope
\begin{equation}\label{eq:region}
 \mathcal M_t=\left\{\sum_c w_t(c)\eta_c\,\sigma(c):
                 -1\le\eta_c\le1\right\}.
\end{equation}
Every point is attained by a random-unitary UCP extension. Its support function in direction $a\in\mathbb R^N$ is
$h_t(a)=\EE\abs{\sum_i a_i\sigma_i}$. Consequently
\begin{align}
 \min_\Phi \frac12\sum_i a_i(1-m_i)
   &=\frac12\left(\sum_i a_i-h_t(a)\right)
                    &&(a_i\ge0),\label{eq:weighted}\\
 \max_\Phi\min_i m_i&=\min_{a\in\Delta_N} h_t(a),
   &&\Delta_N=\{a_i\ge0,\ \textstyle\sum_i a_i=1\}.\label{eq:minimax}
\end{align}
In particular the minimum expected number of down spins is
\begin{equation}\label{eq:cost}
 C_N(t)=\min_\Phi C_Z(\Phi)=\sum_c w_t(c)d(c)
        =\frac{N-\EE\abs{M_N}}2,\qquad
 C_Z(\Phi)=\frac12\sum_i(1-m_i).
\end{equation}
\end{theorem}
\begin{proof}
Let $\lvert x\rangle$ denote a $Z$-basis vector and $P_x=\lvert x\rangle\langle x\rvert$. The projectors $D_c=P_x+P_{x^c}$ resolve the identity in $\B_N$. Under the evolved all-up state their expectations are $w_t(c)$ since the cut mixture sends $\lvert0\rangle$ to members of that class with total probability $w_t(c)$. Every positive extension defines a state and fixes this sum. Its probabilities of $P_x$ and $P_{x^c}$ therefore differ by $\eta_c w_t(c)$, with $\abs{\eta_c}\le1$. The observables $Z_i$ are diagonal, giving the inclusion in \eqref{eq:region}. Conversely assign probabilities $w_t(c)(1\pm\eta_c)/2$ to $X_x,X_{x^c}$. Their conjugations agree on the entire commutant, not merely on its diagonal. This realizes every indicated vector. Each segment in \eqref{eq:region} maximizes $a\cdot m$ by choosing its sign, so the support function and \eqref{eq:weighted} follow. Finally $\min_i m_i=\min_{a\in\Delta_N}a\cdot m$; bilinear minimax on the two compact convex polytopes gives \eqref{eq:minimax}. Taking all weights equal to one gives \eqref{eq:cost}. A minimizing channel uses a lower-weight representative of every class, with arbitrary resolution of ties.
\end{proof}
The state in this theorem is fixed. We do not equate the total and the worst-site objective. At $N=6$, $\gamma t=0.2$, summing the $32$ class probabilities gives $C_6(t)\simeq1.0893978031$ (total $Z$ loss $2C_6$), whereas the minimax \emph{single-site} $Z$ loss $1-\min_{a\in\Delta_6} h_t(a)$ is approximately $0.4323323584$.

\subsection{Time scales for the minimum cost}
The known Ising absolute-magnetization statistics have a direct resource interpretation through \eqref{eq:cost}. The initial slope and the long-time cost on a fixed interval are
\begin{equation}\label{eq:ends}
 C_N'(0)=\gamma\lfloor N^2/4\rfloor,\qquad
 C_N(\infty)=\frac N2-\frac{N}{2^N}\binom{N-1}{\lfloor(N-1)/2\rfloor}.
\end{equation}
Two large-system limits distinguish fixed time from time of order $1/N$:
\begin{align}
 C_N(t)&=\frac N2-\sqrt{\frac{N\coth(\gamma t)}{2\pi}}+o(\sqrt N)
                          &&(N\to\infty,\ t>0\text{ fixed}),\label{eq:clt}\\
 \frac{C_N(u/(\gamma N))}{N}&\longrightarrow
 \frac{1-e^{-u}(I_0(u)+I_1(u))}{2}
                          &&(u\ge0\text{ fixed}).\label{eq:tele}
\end{align}

Here $I_\nu$ is the modified Bessel function. For \eqref{eq:ends}, $p=\gamma t+O(t^2)$ and only a single cut contributes to first order. Its lower weight is $\min(k,N-k)$, whose sum is $\lfloor N^2/4\rfloor$. At $t=\infty$ the symmetrized spins are independent fair signs. To compute $\EE\abs{M_N}$, pair symmetric binomial terms and sum $(N-2k)\binom Nk=N[\binom{N-1}{k}-\binom{N-1}{k-1}]$ up to $k=\lfloor(N-1)/2\rfloor$.

For fixed $t>0$, the symmetrized spins are a stationary two-state irreducible aperiodic Markov chain with $\EE(\sigma_i\sigma_{i+r})=q^r$. The finite-state additive-functional central limit theorem applies to the centered function $\sigma$. Its asymptotic variance is $v=1+2\sum_{r\ge1}q^r=(1+q)/(1-q)=\coth(\gamma t)$. The same pair formula gives
\begin{equation}\label{eq:second}
 \EE M_N^2=N+2\sum_{r=1}^{N-1}(N-r)q^r\le Nv.
\end{equation}
Thus $\abs{M_N}/\sqrt N$ is uniformly integrable, and its mean tends to the folded normal mean $\sqrt{2v/\pi}$. This proves \eqref{eq:clt}.

In the scaling \eqref{eq:tele}, $Np\to u$. The independent lattice walls converge to a rate-$u$ Poisson process on $[0,1]$: their count has a binomial law and, conditional on the count, their locations are a uniform subset without replacement. Conditional on any fixed finite count the ordered rescaled sites thus converge to ordered independent uniform points. Use a uniform global sign here. In the limit the rescaled magnetization is the integral of the alternating sign between successive points. Its absolute value is unchanged by pinning one endpoint, and is bounded by one, so its expectation converges. The free-boundary scaling density of Antal, Droz and R\'acz~\cite[Sec.~IV.C, Eq.~(47)]{ADR} has atoms of total mass $e^{-u}$ at $\pm1$ and interior density, for $s=\sqrt{1-m^2}$,
\[
 \frac{u e^{-u}}2\left(I_0(us)+\frac{I_1(us)}s\right),
 \qquad -1<m<1 .
\]
In their convention the mean number of walls is half the limiting value of $N(1-q)$, namely $u$. Integrate $|m|$ by putting $s=\sqrt{1-m^2}$ on $(0,1)$. The continuous contributions are $e^{-u}I_1(u)$ and $e^{-u}(I_0(u)-1)$, using $(zI_1(z))'=zI_0(z)$ and $I_0'=I_1$. Adding the atoms gives \eqref{eq:tele}, also at $u=0$ by continuity. Its small-$u$ cost fraction is $u/4+O(u^2)$ and its large-$u$ value is $1/2-1/\sqrt{2\pi u}+o(u^{-1/2})$. It is the identification with an extension minimum, rather than a new Ising distribution, that is used here. Figure~\ref{fig:tele} compares the cost with its limit at fixed scaled time.
\begin{figure}[htbp]
\centering
\plate{telegraph-cost}{Panel A: the theoretical cost per site rises with scaled time. The 100-site values follow the curve. Panel B: absolute errors at the same six scaled times for 100, 400 and 1600 sites.}
\caption{Free-boundary crossover at $t=u/(\gamma N)$. (A) The line is the Bessel limit \eqref{eq:tele}; circles give the finite-chain occupation recursion for $N=100$ at $u=0.1,0.5,1,2,5,20$. (B) Absolute differences from the same limit at those six times for $N=100,400,1600$. No curve is fitted or convergence rate inferred.}
\label{fig:tele}
\end{figure}

\section{Pauli costs on a stabilizer commutant}\label{sec:quot}
The preceding operational problem required only positivity. To compare it with a representation-independent quadratic Kraus cost and to control ancillary tests of error, we now treat a general finite stabilizer commutant. This algebra keeps all charge sectors; a single code space would give a different norm test.

Let $V=\F_2^{2N}$ label Hermitian Pauli representatives $P_z$ modulo phase, orthonormal for $2^{-N}\Tr(A^*B)$. Write $[z,z']$ for the binary symplectic pairing giving the sign of commutation. Let $H\subset V$ be isotropic of dimension $r$. Choose commuting stabilizers with label space $H$ and no $-I$. Their commutant $B$ is the span of all $P_z$, $z\in H^\perp$. Pauli conjugations restricted to $B$ coincide exactly modulo $H$, since $(H^\perp)^\perp=H$. Write $C=V/H$, choose a representative $P_c$ for each class, and prescribe
\begin{equation}\label{eq:qw}
 T_w=\sum_{c\in C}w_c\Ad_{P_c}\big|_{B},\qquad w_c\ge0,\quad\sum_c w_c=1.
\end{equation}
Given any nonnegative cost $f:V\to\mathbb R$ with $f(0)=0$, put $d_f(c)=\min_{z\in c} f(z)$. For a full UCP map $\Phi(A)=\sum_a K_a^* A K_a$ expand $K_a=\sum_z k_{az}P_z$ and set
\begin{equation}\label{eq:kcost}
 \mathcal C_f(\Phi)=\sum_{a,z}|k_{az}|^2 f(z).
\end{equation}
This quadratic cost is in a fixed physical Pauli frame, not invariant under arbitrary changes of encoding. The following argument also shows it is independent of the particular Kraus representation.

The maximally entangled test for Pauli channels on a full matrix algebra is standard~\cite{Sacchi}. The next proof places both the input and the distinguishing observable correctly when the prescribed domain is the commutant.
\begin{lemma}[Norm test in one input sector]\label{lem:norm}
For two probability laws $v,w$ on $C$ one has
\[
 \norm{T_v-T_w}_{\cb}=\sum_{c\in C}\abs{v_c-w_c}.
\]
The same norm is obtained when the range $B$ is included in the full matrix algebra.
\end{lemma}
\begin{proof}
Each summand is a complete isometry on $B$; the triangle inequality gives the upper bound. Choose a joint eigenspace $\Hh_s$ of the stabilizers. Its projection $\Pi_s$ is the signed average of stabilizer elements and has rank $D=2^{N-r}$ since all nonscalar Paulis have trace zero. Entangle $\Hh_s$ maximally with a $D$-dimensional reference in a unit vector $\Omega_s$. For $\psi_c=(P_c\otimes I)\Omega_s$,
\[
 \langle\psi_c,\psi_{c'}\rangle=D^{-1}\Tr(\Pi_s P_c^*P_{c'}).
\]
This vanishes for different classes by the stabilizer expansion of $\Pi_s$ and Pauli orthogonality. Representatives of the same class give the same vector up to phase. Each $\psi_c$ lies entirely in one physical sector tensored with the reference because a Pauli permutes the sectors. Hence the signed sum $A=\sum_c\operatorname{sgn}(v_c-w_c)\lvert\psi_c\rangle\langle\psi_c\rvert$ belongs to $B\otimes M_D$ and has norm at most one. Evaluating $((T_v-T_w)\otimes\id)(A)$ on $\Omega_s$ gives $\sum_c|v_c-w_c|$. This is a test in the specified domain even when the range is viewed in the full matrix algebra.
\end{proof}

\begin{theorem}[Reduction to quotient mass]\label{thm:quotient}
The minimum of $\mathcal C_f$ over all full UCP extensions of $T_w$ is $\sum_c w_c d_f(c)$. An exact extension with Kraus Pauli components restricted to a set $F\subset V$ exists precisely when every positive-mass class meets $F$. More generally, with error measured by
\[
 \delta_B(\Phi,T_w)=\tfrac12\norm{\Phi|_B-T_w}_{\cb},
\]
the exact minimum cost at error at most $\delta\in[0,1]$ is
\begin{equation}\label{eq:tv}
 \min_{\TV(v,w)\le\delta}\sum_c v_c d_f(c)
 =\sum_c w_c d_f(c)-
   \max_{\substack{0\le r_c\le w_c\\\sum_c r_c\le\delta}}
             \sum_c r_c d_f(c).
\end{equation}
If $0\in F$, the least error under the hard component restriction $F$ is $\sum_{c:c\cap F=\varnothing}w_c$.
\end{theorem}
\begin{proof}
Average $\Ad_{P_y}^{-1}\Phi\Ad_{P_y}$ uniformly over $y\in V$. Cross terms $P_z^* A P_{z'}$ acquire the sign $(-1)^{[y,z+z']}$, which averages to zero unless $z=z'$. This gives a Pauli channel
\[
 \overline\Phi=\sum_z\nu_z\Ad_{P_z},\qquad
 \nu_z=\sum_a|k_{az}|^2,\qquad \sum_z\nu_z=1 .
\]
The normalization follows from unitality and normalized trace. Orthogonality of the characters on the full $V$ implies the coefficients of this Pauli channel are unique. Thus $\nu_z$ and the cost \eqref{eq:kcost} are independent of Kraus representation. Twirling leaves the cost and all zero component constraints unchanged. Each $\Ad_{P_y}$ preserves $B$ even if it permutes its blocks, and commutes with the target there. Isometric invariance and convexity of the cb norm therefore give $\delta_B(\overline\Phi,T_w)\le\delta_B(\Phi,T_w)$, including when $\Phi(B)$ does not lie in $B$.

The restriction of $\overline\Phi$ is $T_v$ with $v_c=\sum_{z\in c}\nu_z$. The characters on $H^\perp$ distinguish these quotient coefficients, equivalently by Lemma~\ref{lem:norm} a restriction is exact just when $v=w$. Each class costs at least $v_c d_f(c)$. Conversely choose one minimum-cost representative per class with probability $v_c$ to realize that cost and error $\TV(v,w)=\frac12\sum_c|v_c-w_c|$. This proves the exact and hard-support assertions at zero error, and the first minimum in \eqref{eq:tv}.

For any feasible $v$, the removed mass $\sum_c(w_c-v_c)_+$ is at most $\delta$ and the added mass costs at least zero. Conversely remove mass $r_c$ greedily from classes of largest positive cost downwards until $\delta$ or all positive-cost mass is exhausted. A transfer from a lower-cost removal to a higher-cost available class cannot decrease the saving, so this choice solves the maximum. Assign the removed mass to the identity class, of cost zero. This attains the second equality, also when the budget exceeds all useful removals. Finally, laws supported on classes meeting $F$ have total variation at least the mass of inaccessible classes. Assigning that mass to the identity and using allowed representatives attains the bound if $0\in F$.
\end{proof}
Minimum-cost representatives are the usual coset leaders of coding theory; encoding and gauging are related in~\cite{RK}. The scalar extremal-expectation problem on a total-variation ball is classical~\cite{TCC}. What justifies using it for unrestricted quantum competitors here is the cost-preserving twirl together with the restricted-algebra norm test.

\subsection{Exact costs, tails and operational approximation}
Specialize to $H=\{0,[Q]_{\mathrm P}\}$, where $[Q]_{\mathrm P}$ denotes the binary Pauli label of $Q$. The class law \eqref{eq:law} is supported on the $X$ masks modulo complementation, with zero mass elsewhere in $V/H$. For $f(z)=\wt P_z$, $d_f(c)=d(c)$ on its support. Write $C_P=\mathcal C_f$.

\begin{theorem}\label{thm:cap}
For every exact full UCP extension of $T_t$ on $\B_N$, $C_P(\Phi)=C_Z(\Phi)$. Their minimum is $C_N(t)$. At tolerance $\delta\in[0,1]$, the minimum Kraus cost among full UCP maps with $\delta_{\B_N}(\Phi,T_t)\le\delta$ is \eqref{eq:tv} with $w=w_t$ and $d_f=d$ on the support. The same value is the minimum of $C_Z$ over unital positive maps satisfying $\frac12\norm{\Phi|_{\B_N}-T_t}\le\delta$ in ordinary induced norm. If every Kraus Pauli component must have physical weight at most an integer $b\ge0$, the minimum half-cb error is
\begin{equation}\label{eq:tail}
  \Prb_{w_t}\{d(c)>b\}.
\end{equation}
In particular the smallest feasible cap at tolerance $\delta$ is the least integer $b\ge0$ with $\Prb(d\le b)\ge1-\delta$.
\end{theorem}
\begin{proof}
Exactness gives $\Phi(X_i)=X_i$ for all $i$. Expanding the nonnegative sum $\sum_a[K_a,X_i]^*[K_a,X_i]$ using $\sum_a K_a^*K_a=I$ yields $2I-X_i\Phi(X_i)-\Phi(X_i)X_i=0$. Thus every Kraus operator commutes with every $X_i$ and has only $X$-mask components. The cost equality can now be read off without twirling: $K_a\lvert0\rangle=\sum_x k_{ax}\lvert x\rangle$ and the number of down spins is diagonal with eigenvalue $\wt x$. Summing in $a$ gives $C_Z=C_P$. Theorem~\ref{thm:orientation} gives its minimum. The cb statements follow from Theorem~\ref{thm:quotient} with $F=\{z:\wt P_z\le b\}$.

For positive maps under ordinary norm error, put $v_c=\omega_+\Phi(D_c)$. Because $\sum_c s_cD_c$ has norm at most one for $|s_c|\le1$, the sign choices give $\sum_c|v_c-w_t(c)|\le2\delta$. In class $c$ each configuration costs at least $d(c)$, giving the lower bound in \eqref{eq:tv}. The same random-$X$ construction as for the cb case attains it since the ordinary norm does not exceed the cb norm. Indeed the signs of the changes on the projectors test the exact transferred mass already without a reference.
\end{proof}

At $t>0$ every complementary class occurs, including one of lower weight $\lfloor N/2\rfloor$. Hence every Kraus representation of every exact extension in the UCP class contains a component of at least that weight, and the cap is attained. At fixed $t>0$ and $b<N/2$, \eqref{eq:second} gives the lower bound
\[
 \Prb(d>b)=1-\Prb(\abs{M_N}\ge N-2b)
       \ge 1-\frac{N(1+q)}{(1-q)(N-2b)^2}.
\]
For $b=o(N)$ the optimum error tends to one. At $N=6$, $\gamma t=0.2$, allowing $\delta=0.1$ lowers the minimum cost from about $1.0893978$ to $0.7893978$, whereas a cap $b=1$ forces error about $0.3699975$. Figure~\ref{fig:frontier} shows both optimizations. These are channel costs; even a product of channels generated by one-site jumps can have high-weight finite-time Kraus products.
\begin{figure}[htbp]
\centering
\plate{error-frontiers}{Panel A: piecewise linear minimum mean weight falls from 1.0894 to zero as error tolerance increases. Panel B: minimum errors at hard caps zero, one, two, three are 0.594, 0.370, 0.126, zero.}
\caption{Two error frontiers on six sites at $\gamma t=0.2$. (A) Trimming classes of minimum weight $3$, then $2$, then $1$ gives slopes $-3,-2,-1$. Open circles mark changes of slope. At zero error the mean weight is $1.0894$ and the summed $Z$ loss is twice that. (B) A cap $b$ on each Pauli component incurs error $\Prb(d>b)$; its three positive values are the knot abscissas in (A). Filled points highlight the examples $\delta=0.1$ and $b=1$.}
\label{fig:frontier}
\end{figure}

\section{Generator resources are different}\label{sec:gen}
Use the full finite-dimensional Heisenberg GKSL convention
\[
 \G(A)=i[H_0,A]+\sum_a\D_{J_a}(A),\qquad
 \D_J(A)=J^*AJ-\tfrac12\{J^*J,A\}.
\]
No restriction on the Hamiltonian, jump representation, ranges, or connectedness of supports is imposed. For $J_a=\sum_z j_{az}P_z$ define the rate-weighted budget $\mathsf B_f=\sum_{a,z\ne0}|j_{az}|^2f(z)$. Unlike \eqref{eq:kcost} this quantity has units of inverse time when $f$ is a physical body count.

\begin{proposition}[Generator form of the quotient rule]\label{prop:gquot}
On the stabilizer commutant of Section~\ref{sec:quot} prescribe $\sum_{c\ne H}\lambda_c(\Ad_{P_c}-\id)$ with $\lambda_c\ge0$. Then
\[
 \min_\G \mathsf B_f=\sum_{c\ne H}\lambda_c d_f(c).
\]
If there is some active class, the smallest achievable maximum weight of any Pauli component in any jump is $\max_{c:\lambda_c>0}\min_{z\in c}\wt(P_z)$.
\end{proposition}
\begin{proof}
Pauli-averaging the full generator kills the Hamiltonian derivation and eliminates all cross terms in each dissipator, including its anticommutator. The result is $\sum_{z\ne0}\nu_z(\Ad_{P_z}-\id)$ with $\nu_z=\sum_a|j_{az}|^2$. On each $P_y$ with $y\in H^\perp$ matching the prescribed generator gives equality of sums of characters $(-1)^{[z,y]}-1$. Fourier orthogonality on $H^\perp$ fixes the coefficient of each nontrivial character, so $\sum_{z\in c}\nu_z=\lambda_c$ for $c\ne H$. The trivial class makes no contribution there. On the full algebra the same Fourier calculation with $H=0$ shows each $\nu_z$ for $z\ne0$ is fixed by the full averaged generator, so $\mathsf B_f$ is well defined. Every nontrivial class must spend its rate at cost at least its minimum. An absent Pauli component stays absent under twirling. The lower bounds are attained by a jump $\sqrt{\lambda_c}P_z$ on a cheapest representative of each active class for the relevant objective.
\end{proof}

\begin{theorem}[Sharp instantaneous disturbance]\label{thm:generator}
For a full GKSL extension of $\K_N$, put $r_i=-\omega_+(\G(Z_i))$ and let $W$ be the largest Pauli weight occurring with nonzero coefficient in any jump. Then
\begin{align}
 \min_\G \max_i r_i&=\gamma(N-1),&
 \min_\G\sum_i r_i&=2\gamma\lfloor N^2/4\rfloor,\label{eq:rateopt}\\
 \min_\G \mathsf B_{\wt}&=\gamma\lfloor N^2/4\rfloor,&
 \min_\G W&=\lfloor N/2\rfloor.
 \label{eq:jopt}
\end{align}
All four optima are attained by the same generator.
\end{theorem}
\begin{proof}
The initial derivative of $\omega_+\exp(t\G)(Z_i)$ cannot be positive since one is the maximal eigenvalue, so $r_i\ge0$. The positive projection
$(I-Z_i-Z_j+Z_iZ_j)/4$ has zero initial expectation. Its derivative is nonnegative, giving
\begin{equation}\label{eq:pairbound}
 r_i+r_j\ge2\gamma(j-i)\qquad (i<j).
\end{equation}
The endpoint pair bounds the maximum in \eqref{eq:rateopt}. Pairing $i$ with $N+1-i$ for $1\le i\le\lfloor N/2\rfloor$ gives the sum bound since the sum of their distances is $\lfloor N^2/4\rfloor$. This proof needs only a right-differentiable unital positive family starting at the identity and the prescribed initial expectations of the pairs. If each pair derivative has expectation error at most $e$, subtract $e$ on the right of \eqref{eq:pairbound}. The two bounds in \eqref{eq:rateopt} then decrease by at most $e/2$ and $\lfloor N/2\rfloor e$, respectively.

For \eqref{eq:jopt} the full restriction, not just the pair data, matters. In Proposition~\ref{prop:gquot} the active classes are the distinct pairs $\{V_k,QV_k\}$, each with rate $\gamma$ and minimum weight $\min(k,N-k)$. Their highest minimum is $\lfloor N/2\rfloor$ and their minima sum to $\lfloor N^2/4\rfloor$. To attain all the bounds choose the shorter prefix or suffix at each cut. If $N$ is even, split the central rate equally between the two choices. A cut whose chosen side contains $i$ contributes twice its rate to $r_i$. Summing gives
\[
    r_i=2\gamma\abs{i-(N+1)/2}.
\]
For instance, to the left of center the number of strictly shorter prefixes containing $i$ is $\mathord{\lfloor(N-1)/2\rfloor}-i+1$ when this is positive, with another half-rate from the central cut for even $N$. Reflection and the odd-chain central site give the remaining cases.
\end{proof}

The quotient proof also constrains \emph{untwirled} jumps. When the extension matches $\K_N$ on all of $\B_N$, every coefficient outside $I,Q,V_k,QV_k$ vanishes because its squared modulus contributes to a zero nonnegative rate. In particular every $J_a$ commutes with every $X_i$ and the equation $\G(X_i)=0$ gives $[H_0,X_i]=0$. For each cut the squared coefficients of $V_k$ and $QV_k$ sum over $a$ to $\gamma$. Restricting to either $Q$ block additionally identifies their coefficients as $a_{ak}\pm b_{ak}$ in the two blocks, if $a_{ak}$ and $b_{ak}$ denote the prefix and suffix coefficients. Indeed $V_1,\ldots,V_{N-1}$ restrict there to independent traceless Pauli directions: in the $X$ basis the parity constraint makes their independent eigenvalues into $N-1$ binary coordinates. Label the block basis by these prefix coordinates. The restricted prefixes are then the distinct single-site diagonal Paulis on the resulting $(N-1)$ logical qubits, while $I,Q$ restrict to scalars. Twirling in this logical Pauli basis, as in Proposition~\ref{prop:gquot} with trivial stabilizer, reads off the coefficient rate $\sum_a|a_{ak}\pm b_{ak}|^2=\gamma$. These diagonal constraints alone are not a parametrization of all coherent lifts.

The all-up expectation of $[H_0,Z_i]$ is zero. The dissipators give $r_i=2\sum_{a,x:x_i=1}|j_{ax}|^2$. Thus $\sum_i r_i=2\mathsf B_{\wt}$ for every exact extension in this model. In the six-spin example the attaining vector is $\gamma(5,3,1,1,3,5)$ with total $18\gamma$, but the sum of the rates of the cut jumps is only $5\gamma$. Quadratic body-weighted exposure is not a quadratic count of events or a heat cost.

\paragraph{The minimum-weight representative choice need not form a semigroup.}
For $N=3$ the three nontrivial classes have unique weight-one representatives $X_1,X_2,X_3$, each with positive probability for $t>0$. Composing the minimizing random-$X$ channel of Theorem~\ref{thm:orientation} with itself produces positive mass on $X_1X_2$; its time-$2t$ version has none. Distinct full Pauli laws give distinct full channels. The centered optimal generator instead uses $\sqrt\gamma X_1,\sqrt\gamma X_3$. At time $t$ independent endpoint flips give cost $2p$, whereas replacing their simultaneous flip by its complement $X_2$ saves $p^2$, giving the true pointwise minimum $2p-p^2$. Thus \eqref{eq:ends} recovers the optimal initial slope without identifying an optimal Markovian implementation at later times. This calculation is for the specified channels. It does not classify all optimal coherent extensions or decide whether another optimal family is CP-divisible.

\section{A local criterion on the dual generator}\label{sec:local}
Here the hypotheses concern interactions rather than time slices. Suppose a one-site translation-invariant source generator $\mathcal L$ admits a bounded finite-range GKSL interaction with finitely many translated jump types and Hamiltonian terms, with jump supports inside intervals of at most $r$ sites. All infinite sums below act on local observables in the usual local-generator domain. Assume weak spin-flip covariance $\theta\mathcal L=\mathcal L\theta$. Averaging the representation with its spin-flipped copy allows an even Hamiltonian interaction and jumps of definite parity: for each $J$, write $J_\pm=(J\pm\theta(J))/2$ and use $\frac12(\D_J+\D_{\theta(J)})=\D_{J_+}+\D_{J_-}$. By a \emph{local strongly symmetric representation} we mean a representation of this source on the full chain with even local jumps and even local Hamiltonian terms, of the finite-range translated type just specified.

A candidate dual GKSL interaction on the full physical chain need not be translation-invariant. Require it to define its generator on local observables, including the pairs below, with local jumps $K_b$ satisfying the per-site strength bound
\begin{equation}\label{eq:kappa}
 \sup_i\sum_{b:\,i\in\operatorname{supp}K_b}\norm{K_b}^2\le\kappa<\infty.
\end{equation}
Local Hamiltonian terms are understood with convergent action on those observables. Finite-range, uniformly bounded interactions with finitely many terms per site satisfy these requirements.

\begin{theorem}\label{thm:local}
Within these assumptions the KW dual generator $\alpha(\mathcal L|_\B)\alpha^{-1}$ admits an exact full local GKSL realization satisfying \eqref{eq:kappa} if and only if the source admits a local strongly symmetric representation.
\end{theorem}
\begin{proof}
Write $\tr$ for the normalized product trace, and for Hermitian unitaries $S$ define
$\mathcal E_{\mathcal L}(S)=-\operatorname{Re}\tr(S\mathcal L(S))$.
Cyclicity kills the Hamiltonian term. Expanding the square and using $S^2=I$ gives
\[
 \mathcal E_{\mathcal L}(S)=\tfrac12\sum_J\norm{[J,S]}_{2,\tr}^2,\qquad
 \norm{A}_{2,\tr}^2=\tr(A^*A).
\]
This identity does not require the full dissipative evolution to preserve the trace. Set $S_m=X_1\cdots X_m$ and let $g=\sum_\beta\tr(J_{\beta,-}^*J_{\beta,-})$ with one representative per translated odd jump type. Each fully contained odd jump anticommutes with $S_m$ and contributes twice its squared trace norm. Each such type has at least $m-r+1$ translates in the interval for $m\ge r$. The remaining terms have nonnegative contribution. Thus
\[
 \mathcal E_{\mathcal L}(S_m)\ge2(m-r+1)g.
\]
By \eqref{eq:duality}, $\alpha(S_m)=Z_1Z_{m+1}$. For any candidate dual $\G$ only jumps touching at least one endpoint can contribute to $\mathcal E_{\G}(\alpha(S_m))$, and each contributes at most $2\norm{K_b}^2$. The sum is at most $4\kappa$. Exact restriction and trace preservation by $\alpha$ identify the two energies. Letting $m$ grow forces $g=0$. Faithfulness of the local trace then forces each odd component of the averaged representation to vanish. Conversely the KW image of each even local term is local, with bounded support enlargement: write its even Pauli words in $X_j$ and products of adjacent $Z$ bonds within the supporting interval and apply \eqref{eq:duality}. Transform the jumps and Hamiltonian terms individually. The $*$-isomorphism intertwines their dissipators and derivations on $\B$, and the finite-range translated image has bounded per-site strength.
\end{proof}

If $\G$ implements the dual on the specific observable $\alpha(S_m)$ with operator-norm error $e_m$ in the generator action, the identical trace comparison gives $e_m\ge2(m-r+1)g-4\kappa$. An even interacting Hamiltonian contributes zero to this diagnostic, but one cannot infer the finite-time clustering bound \eqref{eq:gap} in its presence. As a limited check, adding onsite $X$ dephasing \emph{without} a Hamiltonian adds dual $Z_jZ_{j+1}$ dephasing. It leaves the endpoint-pair decay unchanged. With positive rates for both onsite Pauli types the unrestricted finite source damps every nonidentity Pauli, yet the pair-variance obstruction \eqref{eq:window} persists on the dual chain. The exact finite-volume resource formulas were derived for \eqref{eq:target}, not by subtracting this extra dissipator from an unknown realization.

The generator and channel problems therefore have different boundaries. The exact finite-time cost and tail probability concern the Pauli expansion of the final map. The trace and variance tests constrain instantaneous or integrated local action, but they supply no matching error frontier for a time-dependent generator subject to a rate or range cap. Nor do they establish charged clustering for arbitrary interacting systems, or predict what is possible when extra reference degrees of freedom are added.

\paragraph{Finite checks.}
The finite formulas can be checked without building a $2^N$-dimensional channel. For instance, grow a sign chain starting with a positive spin. If $u_j(k),v_j(k)$ are the probabilities of $k$ negative spins in $j$ sites ending in a positive or negative spin, respectively, start with $u_1(0)=1$ and use
\[
 \begin{aligned}
 u_{j+1}(k)&=(1-p)u_j(k)+p v_j(k),\\
 v_{j+1}(k)&=p u_j(k-1)+(1-p)v_j(k-1)
 \end{aligned}
\]
with unlisted initial entries and out-of-range indices zero. Weighting $u_N(k)+v_N(k)$ by $\min(k,N-k)$ gives $C_N(t)$. Reversing the chain changes nothing in this computation. On $N=2,\ldots,10$ with $\gamma t=0,0.001,0.03,0.2,1,4$, direct enumeration of \eqref{eq:law} differed from this recursion by at most $9\times10^{-16}$. For $N=2,\ldots,7$ at $\gamma t=0.03,0.2,1$ and $\delta=0,0.01,0.15,0.6,1$, a probability-vector linear program for the first side of \eqref{eq:tv} differed from the trimming formula by less than $1.2\times10^{-15}$. Enumerating every even $Y/Z$-site set for $N=2,\ldots,12$ gave the same generator eigenvalues for the prefix and centered constructions. The four-qubit check with independent Kraus rotations in the two charge sectors had even-restriction error below $10^{-14}$ and verified $C_P=C_Z$ to $10^{-14}$. These finite tests check normalizations and implementations, not the infinite-chain arguments.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Gemini Neon High provided an additional manuscript critique. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}